\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A uniform gap for triangle-free Zarankiewicz problems},
 pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},
 pdfkeywords={triangle-free graphs, codegrees, Zarankiewicz problem, Hadamard matrices}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\term}[1]{\texttt{\detokenize{#1}}}
\allowdisplaybreaks[1]
\title{\bfseries A uniform gap for triangle-free\\Zarankiewicz problems}
\author{Bernardo Quintero\\[-1pt]
\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{December 2026}
\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
How many more edges can a graph have if we replace bipartiteness by
triangle-freeness while keeping a bound on common neighbours?
For every fixed bound of at least four, the limiting lower ratio
is at least $4/\sqrt{15}$. Our main construction arranges copies
of a finite plane in three groups. Signs from an orthogonal matrix make
the excess common neighbours in some copies cancel the deficits in
others. If a Hadamard matrix of order $a$ exists, we obtain the sharp
leading term for three-colourable graphs with codegrees at most $2a$,
even with triangles forbidden. Random signs give asymptotic sharpness
in the three-colourable problem as the codegree bound tends to infinity.
\end{abstract}

\section{Two ways to forbid triangles}

A bipartite graph has no triangles. How much does the converse fail
in an extremal problem? We require that every two distinct vertices
have at most $k$ common neighbours, or equivalently that there be
no copy of $K_{2,k+1}$. We call the number of common neighbours the
\emph{codegree} of the pair. Write
\[
 X_k(n)=\ex(n,\{C_3,K_{2,k+1}\}),\qquad
 Z_k(n)=z(n,K_{2,k+1}),
\]
where $z$ is the maximum for bipartite graphs. All graphs are finite
and simple, and $n$ counts \emph{all} vertices. We allow parts of
different sizes. Throughout, $k$ is a positive integer and is fixed
when $n$ tends to infinity. Put $R_k=\liminf_{n\to\infty}X_k(n)/Z_k(n)$.

\begin{theorem}\label{thm:uniform}
For every $k\ge4$,
\[
 \liminf_{n\to\infty}\frac{X_k(n)}{Z_k(n)}
 \ \ge\ \frac4{\sqrt{15}}.
\]
\end{theorem}

This includes both parities of the forbidden side size $k+1$.
Allen, Keevash, Sudakov and Verstra\"ete
\cite[Theorem~1.6]{AKSV} proved that
\[
 R_{2a}\ge\frac{a+1}{\sqrt{a(a+2)}}\qquad(a\ge1).
\]
Their bound tends to one. To see why, consider their construction
\cite[Section~8.1]{AKSV}. It uses $a+2$ copies of a plane.
Two vertices in different copies can have two common neighbours
in each of the other $a$ copies. This accounts for the whole budget
of $2a$.

We use $3a$ copies in three groups of $a$, and join vertices only
across groups. A pair in different groups still sees just $a$
possible copies for its common neighbours. The difficulty is a pair
in the same group but in different copies. It sees $2a$ copies,
and the bound of two per copy would cost twice as much as we can
afford. We choose the equations of the graph so that, within each
target group, one quadratic character controls every excess and
deficit. Orthogonal rows or columns of a sign matrix then make
their sum zero.

\subsection{Sharpness with three colours}

Let $T_k(n)$ count the maximum edges as in $X_k(n)$ with the added
requirement that the graph be three-colourable. Tait and Timmons
\cite[Theorems~1.1 and~1.2]{TT} proved the upper bound
$(\sqrt{k/6}+o(1))n^{3/2}$ for three-colourable graphs with
codegrees at most $k$. When triangles are allowed they attained
this bound for every even $k$. Lv, Lu and Fang~\cite{LLF} settled $k=1$ and Luo~\cite[Theorems~2 and~3]{Luo}
treated the remaining odd $k$. Tang and Zhao~\cite[Theorems~1.1 and~1.2]{TZ}
recover all these cases in a more general setting.

How often can one attain the same bound while forbidding triangles?
A Hadamard matrix of order $a$ is an
$a\times a$ sign matrix $H$ with $HH^{\mathsf T}=aI$.

\begin{theorem}\label{thm:sharp}
If a Hadamard matrix of order $a$ exists, then
\[
 \lim_{n\to\infty}\frac{T_{2a}(n)}{n^{3/2}}=\sqrt{a/3}.
\]
\end{theorem}

For $a=1$ this already follows from the triangle-free construction
of Allen, Keevash, Sudakov and Verstra\"ete~\cite[Section~8]{AKSV},
as observed for the tripartite bound in~\cite[before Theorem~1.2]{TT}.
For $a>1$ we use cancellation between copies of the plane.
In particular, $a=2$ gives $T_4(n)\sim\sqrt{2/3}\,n^{3/2}$. The
bipartite comparison is
\begin{equation}\label{eq:Z}
 Z_k(n)=\bigl(\sqrt{k/8}+o(1)\bigr)n^{3/2},
\end{equation}
by the pair count and F\"uredi's construction
\cite{F,AKSV}. Thus the same graphs give $R_4\ge2/\sqrt3$ and
$R_5\ge4/\sqrt{15}$. We use only the upper bound in~\eqref{eq:Z}
and prove it below.

For large $k$ there is no need to assume the existence of any
particular Hadamard matrix. The order of the limits matters here.

\begin{theorem}\label{thm:large}
We have
\[
 \lim_{k\to\infty}\liminf_{n\to\infty}
 \frac{T_k(n)}{\sqrt{k/6}\,n^{3/2}}=1.
\]
In particular, $\liminf_{k\to\infty}R_k\ge 2/\sqrt3$.
\end{theorem}

The last assertion is a lower bound for unrestricted triangle-free
graphs. We do not know their sharp leading term in general.

\subsection{Small bounds and sparse orders}

When $k=1$ the forbidden biclique is the four-cycle of
Erd\H{o}s Problem~573. Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK}
disproved the conjecture of Erd\H{o}s that $X_1(n)\sim Z_1(n)$.
Nagy \cite[Theorem~1.3]{N} proved $R_1>1$. At $k=2$ the theorem
of Allen and his coauthors gives $R_2\ge2/\sqrt3$. Thus $k=3$,
corresponding to $K_{2,4}$, is the one positive integer for which
these results leave $R_k>1$ open.

There are stronger bounds at some sparse orders. For $q=2^m$ with
$m\ge3$ odd, the graphs of de Caen, Mathon and Moorhouse
\cite[Theorem~1.1]{CMM} have $2q^2$ vertices, degree $2q-1$,
no triangles and codegrees at most two. See also \cite[Lemma~2.1]{ETT}.
Their edge count divided by $n^{3/2}$ tends to $1/\sqrt2$, giving
a limit superior of at least $2/\sqrt3$ for $X_3/Z_3$.
For the same $q$, a relation in an association scheme of
Abdukhalikov, Bannai and Suda \cite[proof of Theorem~1]{ABS}
has $q^2$ vertices and degree $2(q-1)$. In their notation
\[
 D_1^2=2(q-1)D_0+4D_2+2D_3.
\]
Under the regular representation of the group ring
$\mathbb C[A/C]$, $D_1$ gives the adjacency matrix and $D_0$ the
identity. Hence adjacent pairs have no common neighbours and all
codegrees are at most four.
Here the edge count divided by $n^{3/2}$ tends to one. This gives
limit superiors of at least $\sqrt2$ and $\sqrt{8/5}$ for
$X_4/Z_4$ and $X_5/Z_5$, respectively. For the related earlier association schemes of
de Caen and van Dam see~\cite{CD} and the discussion in~\cite{ABS}.
These comparisons concern sparse sequences of orders.

We first give the construction and its codegree calculation.
Section~\ref{sec:sharp} proves the sharp and large-$k$ results.
Section~\ref{sec:all} fills the gaps between small matrix orders
to prove Theorem~\ref{thm:uniform}. Section~\ref{sec:characters}
supplies an elementary character estimate used to choose the labels.
We end by specifying the scope of the formal proofs.

\section{Parabolas in three groups}\label{sec:construction}

A \emph{class} will be a copy of $\F_p^2$. Arrange $c$ classes in
three groups $A,B,C$. For each pair $i,j$ of classes from different
groups choose a sign $h_{ij}=h_{ji}\in\{-1,1\}$. We may leave
some pairs unused. Write $s_{ij}=h_{ij}$ on used pairs and
$s_{ij}=0$ otherwise, including all pairs within one group. Let $e$
be the number of unordered used pairs. The signs on unused pairs
are immaterial.

For classes $i,j$ and a target group $U$, put
\[
 N_U(i,j)=\sum_{\ell\in U}|s_{i\ell}s_{j\ell}|,\qquad
 C_U(i,j)=\sum_{\ell\in U}s_{i\ell}s_{j\ell}.
\]
Here $N_U$ counts the classes in $U$ that both $i$ and $j$ can
reach. We use the following rules to bound the number of common
neighbours in $U$.
\begin{equation}\label{eq:cost}
 B_U(i,j)=
 \begin{cases}
 N_U(i,j) & i=j,\\
 N_U(i,j)+|C_U(i,j)| & i\ne j\text{ in the same group},\\
 2N_U(i,j) & i,j\text{ in different groups}.
 \end{cases}
\end{equation}

\begin{proposition}\label{prop:recipe}
Suppose $\sum_U B_U(i,j)\le k$ for every $i,j$, including $i=j$.
For every sufficiently large prime $p$ there is a triangle-free
three-colourable graph with codegrees at most $k$ and with
\begin{equation}\label{eq:size}
                 cp^2\ \text{vertices and}\quad ep^2(p-1)\ \text{edges}.
\end{equation}
\end{proposition}

\subsection{Choosing the multipliers}

Write $\chi$ for the quadratic character of $\F_p$, with $\chi(0)=0$.
We use the following elementary fact, proved in
Section~\ref{sec:characters}.

\begin{lemma}\label{lem:sign}
Let $L_1,\ldots,L_u$ be pairwise nonproportional nonzero linear
forms on a finite-dimensional vector space over $\F_p$. Let another
list consist of $v$ nonzero linear forms. If $p$ is sufficiently
large in terms of $u,v$, there is a point at which the $\chi(L_i)$
take any prescribed signs and all forms in the second list are
nonzero.
\end{lemma}

Choose distinct scalars $x_i\in\F_p$, one for each class, with
\begin{align}
 \chi(x_i+x_j)&=h_{ij},\label{eq:pairs}\\
 \chi(x_i+x_j+x_\ell)&=-\chi(-2)h_{ij}h_{i\ell}h_{j\ell}.
 \label{eq:triples}
\end{align}
In each line the classes come from different groups. Also require
$x_i+x_j+2x_\ell\ne0$ for all indices. These conditions are
consistent by Lemma~\ref{lem:sign}. Indeed, the forms in the two
displays have distinct supports when indexed by unordered pairs
and triples. The tests for distinctness and the last nonvanishing
conditions are nonzero forms for $p\ge5$.

Orient the groups cyclically $A\to B\to C\to A$. Set
$m_{ij}=x_i+x_j$ in the forward direction and $m_{ji}=-m_{ij}$.
On each used pair join $u$ in class $i$ to $v$ in class $j$ when
\begin{equation}\label{eq:edge}
                     u-v=m_{ij}(z,z^2),\qquad z\in\F_p^\times.
\end{equation}
This is the edge rule of \cite[Section~8.1]{AKSV}. The change is the
dependence among the multipliers. Each is nonzero, so every vertex
of class $i$ has $p-1$ neighbours in class $j$. This proves the
counts in~\eqref{eq:size}. Colouring by group uses three colours.

\subsection{One discriminant per target group}

\begin{proof}[Proof of Proposition~\ref{prop:recipe}]
Fix distinct vertices in classes $i,j$ with coordinate difference
$(X,Y)$. In a class $\ell$ accessible to both, write
$m=m_{i\ell}$ and $m'=m_{j\ell}$. Each common neighbour gives a
solution to
\begin{equation}\label{eq:quadratic}
                  X=mz-m'w,\qquad Y=mz^2-m'w^2.
\end{equation}
Different neighbours give different solutions. We may allow zero
parameters for an upper bound.

If $i=j$, then $m=m'$. For $X=0$ there is no solution, as that
would give $Y=0$. Otherwise $X$ determines $z-w$ and $Y/X$ gives
$z+w$. This proves the first line of~\eqref{eq:cost}.

Now let $i\ne j$. The difference $\Delta=m-m'$ is nonzero. Up to
sign it is $x_i-x_j$ within a group, and $x_i+x_j+2x_\ell$ across
groups. The identity
\begin{equation}\label{eq:discr}
                 X^2-\Delta Y=mm'(z-w)^2
\end{equation}
counts the solutions exactly when zero parameters are allowed.
Indeed, $X$ and $z-w$ determine $z,w$ uniquely, and then the
identity gives the second equation in~\eqref{eq:quadratic}. The count is
\begin{equation}\label{eq:character}
            1+\chi(mm')\chi(X^2-\Delta Y).
\end{equation}
It is at most two, giving the third line of~\eqref{eq:cost}.

Suppose $i,j$ lie in the same group. Now $\Delta$ is constant as
$\ell$ runs through a given target group $U$. The two orientation
signs cancel in $mm'$, giving $\chi(mm')=h_{i\ell}h_{j\ell}$.
Summing~\eqref{eq:character} over the accessible classes in $U$ gives
\[
             N_U(i,j)+C_U(i,j)\chi(X^2-\Delta Y).
\]
This is at most the second bound in~\eqref{eq:cost}.

It remains to show that adjacent vertices have no common neighbour.
Here $i,j,\ell$ are in three different groups. Put $r=m_{ij}$.
The cyclic orientation gives
\[
 mm'(r^2-\Delta r)=
 -2(x_i+x_j)(x_i+x_\ell)(x_j+x_\ell)(x_i+x_j+x_\ell).
\]
The right side has character $-1$ by~\eqref{eq:pairs}
and~\eqref{eq:triples}. As $(X,Y)=r(t,t^2)$ for a nonzero $t$,
the count in~\eqref{eq:character} is zero.
\end{proof}

\subsection{Passing to every order}\label{sec:pad}

Suppose that~\eqref{eq:size} holds for all sufficiently large
primes $p\equiv2\pmod3$, with $c,e$ fixed. The prime number
theorem for arithmetic progressions gives such a prime
$p\le\sqrt{n/c}$ with $p=(1-o(1))\sqrt{n/c}$. Indeed for
any fixed $\epsilon\in(0,1)$ the number of these primes in
$((1-\epsilon)x,x]$ is asymptotic to $\epsilon x/(2\log x)$.
Add isolated vertices to reach order $n$. The edge count is
\[
                    (e/c^{3/2}+o(1))n^{3/2}.
\]
The residue condition allows us to use this same step for one
other construction in Section~\ref{sec:all}.

For the matching upper bounds, let $W$ be an independent set of
size $s$ in an $n$-vertex graph of maximum codegree at most $k$. Let $d$
be the number of edges meeting $W$ and $b=n-s$. Summing squared
degrees into $W$ over the vertices outside $W$ counts $d$ diagonal
terms and at most $ks(s-1)$ others. Thus
\[
                d^2\le b(d+ks^2),\qquad d\le b+s\sqrt{kb}.
\]
In a bipartite graph take $W$ to be the smaller part.
Then $s^2(n-s)\le n^3/8$, so
\begin{equation}\label{eq:upper}
                  Z_k(n)\le n+\sqrt{k/8}\,n^{3/2}.
\end{equation}
For three independent parts of sizes $s_i$, summing the same bounds
counts every edge twice. If $E$ is the total number of edges, then
\[
 2E\le2n+\sqrt{k}\sum_{i=1}^3s_i\sqrt{n-s_i}
 \le 2n+\sqrt{kn\sum_i s_i(n-s_i)}
 \le 2n+\sqrt{2k/3}\,n^{3/2}.
\]
In particular
\begin{equation}\label{eq:tripupper}
           T_k(n)\le n+\sqrt{k/6}\,n^{3/2}.
\end{equation}
By~\eqref{eq:upper}, any construction as in~\eqref{eq:size}
for $X_k$ therefore gives
\begin{equation}\label{eq:ratio}
                         R_k^2\ge\frac{8e^2}{c^3 k}.
\end{equation}

\section{Orthogonal and nearly orthogonal signs}\label{sec:sharp}

Put $a$ classes in each group, use every pair across groups and
take the same $a\times a$ sign matrix $H$ on the three blocks
$AB,AC,BC$. In each block the earlier group in alphabetical
order indexes the rows. Thus a pair of classes within one group
uses either two rows or two columns of $H$ in any other group.

\begin{lemma}\label{lem:coherence}
Suppose distinct rows of $H$ have inner products of absolute value
at most $b$, and likewise for distinct columns. If $2(a+b)\le k$,
then
\[
 \liminf_{n\to\infty}\frac{T_k(n)}{n^{3/2}}\ge\sqrt{a/3},
 \qquad R_k\ge\sqrt{\frac{8a}{3k}}.
\]
\end{lemma}

\begin{proof}
Two vertices in a single class cost at most $2a$ in~\eqref{eq:cost}.
For two distinct classes in a group, each of the other two groups
contributes at most $a+b$. Across groups only the third group
contributes, with bound $2a$. Apply Proposition~\ref{prop:recipe}
with $c=3a$ and $e=3a^2$, then Section~\ref{sec:pad}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Take $b=0$ in Lemma~\ref{lem:coherence}. A Hadamard matrix
satisfies both orthogonality conditions since its inverse is
$H^{\mathsf T}/a$. The upper bound~\eqref{eq:tripupper} has
exactly the required leading term for $k=2a$.
\end{proof}

The smallest nontrivial example is
$\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$.
For the two classes in $A$, the two terms in $C_B$ are $1,-1$.
In~\eqref{eq:character} a count of two in the first class of $B$
forces a count of zero in the second. If the discriminant vanishes
both counts are one. The same happens in $C$, so there are at most
four common neighbours altogether.

There is a short way to get the limit in Theorem~\ref{thm:large}.
By the prime number theorem in arithmetic progressions we may choose
a prime $q\equiv3\pmod4$ with $a=q+1\le k/2$ and $2a/k\to1$.
Paley's construction \cite{P} gives a Hadamard matrix of order $a$.
Apply Theorem~\ref{thm:sharp} and use $T_{2a}(n)\le T_k(n)$.
The next proof gives an explicit error bound without selecting
Hadamard orders.

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Choose the entries of $H$ independently and uniformly from
$\{-1,1\}$. For any two distinct rows their inner product $S$ is
a sum of $a$ independent uniform signs. For $\lambda>0$,
\[
 \E\exp(\lambda S)=(\cosh\lambda)^a\le\exp(a\lambda^2/2).
\]
Taking $\lambda=b/a$ and applying the same estimate to $-S$ gives
$\Prb(|S|>b)\le2\exp(-b^2/(2a))$ for $b>0$. This also holds
for columns. There are $a(a-1)$ unordered pairs in all, so some
matrix satisfies both conditions of Lemma~\ref{lem:coherence} if
\[
                        b^2\ge 2a\log(4a^2).
\]
For $k$ sufficiently large put
$b=\lceil\sqrt{k\log(k^2)}\rceil$ and $a=\lfloor k/2\rfloor-b$.
Then $a>0$, $2(a+b)\le k$ and the displayed condition holds.
Consequently
\begin{equation}\label{eq:random}
 1\ \ge\ \liminf_{n\to\infty}\frac{T_k(n)}{\sqrt{k/6}\,n^{3/2}}
 \ \ge\ \sqrt{\frac{2a}{k}},
 \qquad R_k\ge\frac2{\sqrt3}\sqrt{\frac{2a}{k}} .
\end{equation}
The upper bound is~\eqref{eq:tripupper}, and $2a/k\to1$.
\end{proof}

\paragraph{A faster rate from Hadamard orders.}
The loss in~\eqref{eq:random} is $O(\sqrt{(\log k)/k})$.
A result of Kolpakov \cite[Corollary~2]{K} improves the rate. For an absolute constant $C$ put
$g(x)=2^{C3^{\log^*x}}$, with $\log^*$ the iterated binary logarithm
counting steps to reach at most two. For all sufficiently large $x$
there is a Hadamard order in $(x,x+g(x)]$. Apply this with
$x=k/2-g(k)$. Since $g$ is nondecreasing, the resulting order $a$
satisfies $k/2-g(k)<a\le k/2$. Lemma~\ref{lem:coherence} now gives
the lower bounds in~\eqref{eq:random} with loss $O(g(k)/k)$.
The random proof keeps Theorem~\ref{thm:large} independent of this input.

\section{Filling the gaps between orders}\label{sec:all}

For the uniform bound our numerical target in~\eqref{eq:ratio} is
\begin{equation}\label{eq:goal}
                           15e^2\ge2c^3 k .
\end{equation}
Write $H_a$ for the construction with a Hadamard matrix of order
$a$. It has $c=3a$, $e=3a^2$ and works for $2a\le k\le5a/2$.
We begin with a modification that lets us use a larger matrix
while saving two in the maximum codegree.

\subsection{Omitting the diagonal}

Take a matrix of order $a$ with zero diagonal and signs elsewhere.
Use it on all three blocks as in Section~\ref{sec:sharp}, omitting
the zero entries. Suppose the inner products of distinct rows
and of distinct columns have absolute value at most one. Denote
this construction by $P_a$. Now
\[
           c=3a,\qquad e=3a(a-1),\qquad k\ge 2(a-1).
\]
Indeed a class reaches $2(a-1)$ classes. Two different classes in
the same group reach $a-2$ common classes in each other group,
at a cost of at most $a-1$ per group. Two classes in different
groups reach at most $a-1$ common classes in the third group.

Here are all the matrices we need. For an odd prime power $q$,
let $D_{xy}=\chi(x-y)$ on $\F_q$, where $\chi$ now denotes the
quadratic character there. Distinct rows have inner product $-1$,
since $(x-z)/(y-z)$ runs through $\F_q\setminus\{1\}$ as
$z$ runs through $\F_q\setminus\{y\}$. The same holds for columns.
This gives $P_7$ and $P_{11}$. Border $D$ with a row and a column
of ones, with zero at their intersection, to get a matrix $J$
of order $q+1$. Since distinct rows of $D$ have inner product $-1$
and every row and column sums to zero,
\[
                  JJ^{\mathsf T}=qI.
\]
This gives $P_6,P_8,P_{12}$. When $q\equiv3\pmod4$, $J$ becomes
skew-symmetric on negating the added row. Adding the identity
then gives a Hadamard matrix, the construction of Paley \cite{P}.
In particular $q=11,19,27$ supply $H_{12},H_{20},H_{28}$.

For $P_{16}$ start with $H=(1)$ and apply
\[
        H\longmapsto
        \begin{pmatrix}H&H\\-H^{\mathsf T}&H^{\mathsf T}\end{pmatrix}
\]
four times. Direct multiplication shows that this preserves the
Hadamard property and $H+H^{\mathsf T}=2I$. This also supplies
$H_2,H_4,H_8,H_{16}$. Subtract the identity at order sixteen
to obtain orthogonal rows and columns with zero diagonal.

\subsection{Two small patterns}

\paragraph{Codegree thirteen.}
Start with $P_8$ from the bordered matrix above and label the classes
in each group $0,\ldots,7$. In cyclic order $A\to B\to C\to A$,
omit the pairs going from $i$ to $i+4$ for $0\le i<4$.
This removes a matching covering all classes, so each reaches
thirteen others. For distinct classes in the same group the old
bound is twelve by orthogonality. Removing one common target lowers
$N_U$ by one and increases $|C_U|$ by at most one.
Across groups, differing indices already exclude two classes in
the third group. With equal indices, one of the new omissions
excludes a second class there. Thus $c=24$, $e=168-12=156$ works.

\paragraph{Codegree eleven.}
Take six classes in each of $A,B$ and seven in $C$. The following
three arrays give $s_{ij}$ in row order, with the earlier group
indexing rows. A zero means that the pair is omitted.
\begin{center}
\begin{tabular}{ccc}
\toprule
$AB$ & $AC$ & $BC$\\
\midrule
\texttt{-{}-{}+{}-{}+{}0} & \texttt{-{}0{}+{}-{}+{}+{}-} & \texttt{-{}-{}+{}0{}+{}+{}0}\\
\texttt{+{}0{}+{}+{}+{}-} & \texttt{+{}+{}0{}+{}+{}-{}-} & \texttt{+{}+{}+{}+{}+{}0{}-}\\
\texttt{+{}+{}+{}-{}0{}+} & \texttt{+{}+{}0{}-{}+{}+{}+} & \texttt{+{}+{}+{}-{}0{}+{}+}\\
\texttt{-{}+{}0{}+{}+{}+} & \texttt{-{}0{}+{}+{}+{}-{}+} & \texttt{-{}+{}+{}0{}+{}-{}+}\\
\texttt{+{}-{}-{}0{}+{}+} & \texttt{0{}-{}-{}+{}+{}+{}+} & \texttt{+{}-{}-{}+{}+{}0{}+}\\
\texttt{0{}-{}+{}+{}-{}+} & \texttt{+{}-{}+{}+{}-{}+{}0} & \texttt{-{}+{}-{}+{}0{}+{}+}\\
\bottomrule
\end{tabular}
\end{center}
There are $30+36+35=101$ used pairs. For example the first two
rows of $AB$ have four common nonzero positions with products
$-1,1,-1,1$. In $AC$ they have five with products
$-1,-1,1,-1,1$. The total in~\eqref{eq:cost} is $4+5+1=10$.
The full count is short enough to give the distribution. The
entries below are the numbers of unordered pairs of classes at
each value of $\sum_U B_U(i,j)$, counting each diagonal pair once.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
& $6$ & $8$ & $10$ & $11$\\
\midrule
Same class & 0 & 0 & 7 & 12\\
Different classes in one group & 0 & 6 & 45 & 0\\
Different groups & 20 & 30 & 70 & 0\\
\bottomrule
\end{tabular}
\end{center}
In particular we can take $c=19$, $e=101$.

\subsection{The uniform comparison}

We use one earlier construction. For $p\equiv2\pmod3$, $p>2$,
take the Cayley graph on $\F_p^2$ with generators
\[
                       (x,\pm x^2),\qquad x\ne0 .
\]
The graph arose in discussions between Eberhard and
\'O Cath\'ain. Eberhard, Taranchuk and Timmons
\cite[Theorem~1.6 and the preceding paragraph]{ETT} study it for $p\equiv11\pmod{12}$ and obtain diameter two.
We need only the following two properties. A triangle would give
three nonzero first coordinates summing to zero and a signed sum
of their squares equal to zero. For mixed signs this forces the
product of two coordinates to vanish. For equal signs, eliminating
the third gives $x^2+xy+y^2=0$, impossible since $\F_p^\times$
has no element of order three. For a codegree, write a nonzero
displacement as a difference of two generators. Each choice of
opposite signs leaves a quadratic equation after the first coordinate
is fixed. Equal signs leave a linear equation with at most one
solution, or no solution if the first displacement is zero. Thus
the bound is $2+2+1+1=6$. There are $p^2$ vertices of degree
$2(p-1)$, giving~\eqref{eq:size} with $c=e=1$. Thus this earlier
construction alone gives $R_6\ge 2/\sqrt3$ and $R_7\ge\sqrt{8/7}$
after padding to all sufficiently large orders.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Here is a choice for each $4\le k<32$.
In each row it suffices to check the codegree at the left endpoint
and~\eqref{eq:goal} at the right endpoint.
\begin{center}
\begin{tabular}{clrr@{\qquad}clrr}
\toprule
$k$ & Construction & $c$ & $e$ & $k$ & Construction & $c$ & $e$\\
\midrule
$4,5$ & $H_2$ & 6 & 12 & $14,15$ & $P_8$ & 24 & 168\\
$6,7$ & Cayley & 1 & 1 & $16$--$20$ & $H_8$ & 24 & 192\\
$8,9$ & $H_4$ & 12 & 48 & $21$ & $P_{11}$ & 33 & 330\\
$10$ & $P_6$ & 18 & 90 & $22,23$ & $P_{12}$ & 36 & 396\\
$11$ & Three arrays & 19 & 101 & $24$--$30$ & $H_{12}$ & 36 & 432\\
$12$ & $P_7$ & 21 & 126 & $31$ & $P_{16}$ & 48 & 720\\
$13$ & $P_8$ less a matching & 24 & 156 & & & &\\
\bottomrule
\end{tabular}
\end{center}
Equality in~\eqref{eq:goal} occurs at $k=5,20,30$.

For $k\ge32$ take a power of two $M$ with $32M\le k<64M$.
Choose $a$ largest among $16M,20M,24M,28M$ with $2a\le k$.
All four orders exist by doubling, starting from powers of two
or the Paley orders above. Consecutive orders, including $32M$
as the next one, have ratio at most $5/4$. Thus $k<5a/2$ and
$H_a$ works. This proves the result by~\eqref{eq:ratio}.
\end{proof}

\section{Prescribing the characters}\label{sec:characters}

The character input needed for Lemma~\ref{lem:sign} is weak.
The degree is fixed before the prime grows, and we only need
an arbitrarily small relative error. We give a version of
Stepanov's method \cite{S} so the argument can be checked directly.

\begin{lemma}\label{lem:step}
Let $f\in\F_p[X]$ have degree $d\ge1$ and $d$ distinct roots in
$\F_p$. For each positive integer $t$ and all sufficiently large
$p$ in terms of $d,t$,
\[
                   t\left|\sum_{x\in\F_p}\chi(f(x))\right|\le p.
\]
\end{lemma}

\begin{proof}
We bound the two sets $S_\sigma=\{x:f(x)^{(p-1)/2}=\sigma\}$,
$\sigma=\pm1$, separately. Set
\[
 C=2t+1,\quad D=Cd-1,\quad A=D(Dd+1)+1,\quad b=(p-1)/2
\]
and assume $p\ge 2A+1$. We seek a polynomial
\[
 P(X)=\sum_{k=0}^{C-1} f(X)^{bk}
        \sum_{j=0}^{d-1}\sum_{i=0}^{A-1} c_{kji}X^{pj+i}
\]
with a zero of multiplicity at least $D$ at every point of
$S_\sigma$. The factors $X^{pj}$ and $f^{bk}$ give many coefficients,
yet on this set they reduce to $X^j$ and $\sigma^k$.

First, nonzero coefficients cannot all cancel. Otherwise divide
the identity $P=0$ by $f^{bk}$ for the least $k$ with a nonzero
coefficient. At each root $a$ of $f$, reduce modulo $(X-a)^A$.
The later terms vanish since $b\ge A$, and $X^p$ reduces to $a$
because $X^p-a=(X-a)^p$ and $A<p$.
Thus
\[
                     \sum_{i<A}X^i\sum_{j<d} c_{kji}a^j=0
\]
as a polynomial, since the degree is less than $A$. For each $i$,
the inner polynomial in $a$ has degree less than $d$ and vanishes
at all $d$ roots, a contradiction.

Apply $\partial=f\,d/dX$ successively. The effect of $\partial^r$
on a single term is
\[
  \partial^r(f^{bk}X^{pj}X^i)
   =f^{bk}X^{pj}\bigl(f\,d/dX+bk f'\bigr)^r X^i.
\]
After the two reductions valid on $S_\sigma$, we obtain for each
$0\le r<D$ a polynomial of degree at most $A+Dd$.
Indeed $j\le d-1$, $i\le A-1$ and each application adds at most
$d-1$ to the degree. Setting all these polynomials identically
zero costs at most $D(A+Dd+1)=CdA-1$ homogeneous linear equations.
Choose a nonzero solution. Since $f$ does not vanish on $S_\sigma$
and $D<p$, the vanishing of the first $D$ iterates, starting
at $r=0$, forces the claimed multiplicity. For example, a root of
multiplicity $0<r<D$ would lose exactly one at each application
of $\partial$ until the value became nonzero.

Counting zeros with multiplicity gives
\[
 2D|S_\sigma|\le 2\deg P
 \le 2A+2p(d-1)+(p-1)(C-1)d\le (D+d)p .
\]
As $D\ge 2td$, we have $2|S_\sigma|\le p+p/(2t)$. The two sizes
sum to $p-d$, so their absolute difference is at most
$p/(2t)+d\le p/t$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sign}]
Choose a vector $v_0$ on which all $u+v$ forms are nonzero.
Each forbidden hyperplane costs a fraction $1/p$ of the space.
Next choose $w$ so that the $u$ roots of the linear polynomials
$L_i(w+Xv_0)$ are distinct. Each coincidence forbids a proper
hyperplane in $w$ by nonproportionality.

For desired signs $\epsilon_i$, sum
\[
               \prod_{i=1}^u(1+\epsilon_i\chi(L_i(w+xv_0)))
\]
over $x\in\F_p$. The constant term contributes $p$. Each of the
other $2^u-1$ terms in the expansion has sum at most
$p/2^{u+1}$ in absolute value by Lemma~\ref{lem:step}, since
the product of the relevant forms on the line has distinct roots.
The total exceeds $p/2$. Removing all zeros of all the forms
costs at most $2^u(u+v)$, so some term of the original sum survives
with positive value. All its signs are correct.
\end{proof}

\section{Formal proofs}\label{sec:formal}

The accompanying Lean~4.34.1 project defines $X_k,Z_k,T_k$ as
maxima over simple graphs on $\{0,\ldots,n-1\}$. The triangle
condition is included in both $X_k$ and $T_k$. All three main
theorems have formal statements in the namespace \term{Parabola}.
\begin{center}
\begin{tabular}{ll}
\toprule
Result & Declaration\\
\midrule
Theorem~\ref{thm:uniform} & \term{uniform_gap_real_liminf}\\
Theorem~\ref{thm:sharp} & \term{sharp_tripartite_density_limit}\\
Theorem~\ref{thm:large}, tripartite limit & \term{uniform_tripartite_liminf_limit}\\
Theorem~\ref{thm:large}, unrestricted lower bound & \term{uniform_large_liminf}\\
\bottomrule
\end{tabular}
\end{center}
The last declaration uses an extended-real outer limit inferior.
The inner limit inferiors are real. The proof of
Theorem~\ref{thm:sharp} takes the sign matrix with its row and
column identities as input. The finite constructions used in
Theorem~\ref{thm:uniform} include the matrices themselves.
The formal version of~\eqref{eq:cost} uses one common sign matrix,
with entries omitted separately in each block. This covers all
patterns used here. For the nineteen classes the project retains
six, six and seven indices from three copies of a seven-element set.

The proofs include the character estimate and the prime window
of Section~\ref{sec:pad}. For the latter the project adapts parts
of \emph{PrimeNumberTheoremAnd} \cite{PNTA}. The supplement records
the exact files, modifications and license. Comparisons with
earlier constructions, the lower bound in~\eqref{eq:Z} and the
optional rate from \cite{K} are outside the formal proofs.

\paragraph{Use of AI.}
AI assisted with the research, proofs, exposition, formalization
and verification.


\begin{thebibliography}{99}
\raggedright

\bibitem{ABS}
K. Abdukhalikov, E. Bannai and S. Suda.
\doi{10.1016/j.jcta.2008.07.002}{Association schemes related to
universally optimal configurations, Kerdock codes and extremal Euclidean line-sets}.
\emph{J. Combin. Theory Ser. A} \textbf{116} (2009), 434--448.
\printdoi{10.1016/j.jcta.2008.07.002}.

\bibitem{AKSV}
P. Allen, P. Keevash, B. Sudakov and J. Verstra\"ete.
\doi{10.1016/j.jctb.2014.01.007}{Tur\'an numbers of bipartite graphs
plus an odd cycle}.
\emph{J. Combin. Theory Ser. B} \textbf{106} (2014), 134--162.
\printdoi{10.1016/j.jctb.2014.01.007}.

\bibitem{CMM}
D. de Caen, R. Mathon and G.~E. Moorhouse.
\doi{10.1023/A:1022429800058}{A family of antipodal distance-regular
graphs related to the classical Preparata codes}.
\emph{J. Algebraic Combin.} \textbf{4} (1995), 317--327.
\printdoi{10.1023/A:1022429800058}.

\bibitem{CD}
D. de Caen and E.~R. van Dam.
\doi{10.1023/A:1008385102731}{Association schemes related to Kasami
codes and Kerdock sets}.
\emph{Des. Codes Cryptogr.} \textbf{18} (1999), 89--102.
\printdoi{10.1023/A:1008385102731}.

\bibitem{ETT}
S. Eberhard, V. Taranchuk and C. Timmons.
\href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p235.pdf}{Examples
of diameter-2 graphs with no triangle or $K_{2,t}$}.
\emph{Australas. J. Combin.} \textbf{94} (2026), 235--242.
\href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p235.pdf}{Journal PDF}.

\bibitem{F}
Z. F\"uredi.
\doi{10.1006/jcta.1996.0067}{New asymptotics for bipartite Tur\'an numbers}.
\emph{J. Combin. Theory Ser. A} \textbf{75} (1996), 141--144.
\printdoi{10.1006/jcta.1996.0067}.

\bibitem{HHKK}
W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer.
\emph{A counterexample to the Erd\H{o}s triangle--four-cycle asymptotic}.
\href{https://hexagonmath.org/2611.00749v1}{Hexagon 2611.00749v1} (2026).

\bibitem{K}
A. Kolpakov.
\emph{Hadamard orders in short intervals}.
\href{https://hexagonmath.org/2612.00445v3}{Hexagon 2612.00445v3} (2026).

\bibitem{PNTA}
A. Kontorovich and contributors.
\emph{PrimeNumberTheoremAnd}. Lean project, release v4.34.0,
\href{https://github.com/AlexKontorovich/PrimeNumberTheoremAnd/tree/c39a751132c88b6e8080b74c74023fd95b3d8be0}{commit \texttt{c39a751132c8}} (2026).

\bibitem{Luo}
Z. Luo.
\emph{On the precise asymptotics of $ex(n,n,n,K_{2,t})$ for even $t$}.
\href{https://arxiv.org/abs/2509.21756}{arXiv:2509.21756} (2025).

\bibitem{LLF}
Z. Lv, M. Lu and C. Fang.
\doi{10.1002/jcd.21742}{A note on 3-partite graphs without 4-cycles}.
\emph{J. Combin. Des.} \textbf{28} (2020), 753--757.
\printdoi{10.1002/jcd.21742}.

\bibitem{N}
Z.~L. Nagy.
\emph{Dense graphs of girth five}.
\href{https://arxiv.org/abs/2612.27630v1}{arXiv:2612.27630v1} (2026).

\bibitem{P}
R.~E.~A.~C. Paley.
\doi{10.1002/sapm1933121311}{On orthogonal matrices}.
\emph{J. Math. Phys.} \textbf{12} (1933), 311--320.
\printdoi{10.1002/sapm1933121311}.

\bibitem{S}
S.~A. Stepanov.
\doi{10.1070/IM1969v003n05ABEH000834}{On the number of points of a
hyperelliptic curve over a finite prime field}.
\emph{Math. USSR-Izv.} \textbf{3} (1969), 1103--1114.
\printdoi{10.1070/IM1969v003n05ABEH000834}.

\bibitem{TT}
M. Tait and C. Timmons.
\doi{10.1002/jcd.21654}{The Zarankiewicz problem in 3-partite graphs}.
\emph{J. Combin. Des.} \textbf{27} (2019), 391--405.
\printdoi{10.1002/jcd.21654}.
\bibitem{TZ}
Y. Tang and Y. Zhao.
\emph{Tripartite Zarankiewicz numbers and norm graphs}.
\href{https://arxiv.org/abs/2608.11554}{arXiv:2608.11554} (2026).
\end{thebibliography}
\end{document}